\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[a4paper,margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage[hidelinks]{hyperref}
\newcommand{\leanrepo}{\url{https://github.com/xttglobal/ramanujan-ternary-form-and-regular-ternary-forms}}
\hypersetup{pdftitle={Ramanujan's ternary quadratic form and the last fourteen candidates on the Jagy--Kaplansky--Schiemann list},pdfauthor={Julius Chandler}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem*{theoremAx}{Theorem A}
\newtheorem*{theoremBx}{Theorem B}

\theoremstyle{definition}

\theoremstyle{remark}

\DeclareUrlCommand\code{\urlstyle{tt}\Urlmuskip=0mu\relax}
\theoremstyle{plain}
\newtheorem*{thmC}{Theorem C}
\newtheorem*{thmD}{Theorem D}
\newtheorem*{thmE}{Theorem E}
\newtheorem*{thmF}{Theorem F}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\disc}{\operatorname{disc}}
\newcommand{\lcm}{\operatorname{lcm}}
\newcommand{\leg}[2]{\left(\frac{#1}{#2}\right)}
\begin{document}
\title[Ramanujan's form and the last fourteen candidates]{Ramanujan's ternary quadratic form\\ and the last fourteen candidates\\ on the Jagy--Kaplansky--Schiemann list}
\author{Julius Chandler}
\address{XTT, Dubai, United Arab Emirates}
\email{contact@xtt.com}
\urladdr{https://orcid.org/0009-0002-4023-0380}
\renewcommand{\urladdrname}{{\itshape ORCID}}
\thanks{The results and proofs in this paper were produced by AI systems in research directed by the author at XTT}
\date{20 December 2026. First posted on Zenodo on 20 December 2026, \href{https://doi.org/10.5281/zenodo.25444944}{doi:10.5281/zenodo.25444944}}
\begin{abstract}
Ramanujan's form $x^2+y^2+10z^2$ misses exactly eighteen locally represented positive integers, the largest being 2719. We prove regularity for the last fourteen candidates on the list of 913 primitive positive definite ternary forms announced by Jagy, Kaplansky and Schiemann. We build on Ono and Soundararajan, Chandee, Oh and Lemke Oliver. We identify the twists needed to apply the zero theorems of Alp\"oge and Anthropic's Claude for Dirichlet L-functions and of OpenAI for elliptic curves. We verify the Hecke eigenvalues, recompute the bounds and check the finite ranges. This also proves Kaplansky's exception lists, obtained conditionally by Reinke, and the Hanusa--Nath conjecture treated by Hanson and Jameson. We settle two cases of Rouse's odd representation conjecture and one case of Bordignon and Cherubini's conjecture.
\end{abstract}
\maketitle

\section{The results}

In 1916 Ramanujan described the even integers missed by
$x^2+y^2+10z^2$ and listed odd exceptions through 391. Jones, Pall and
Gupta added 679 and 2719. Galway found no further exceptions below
$2\cdot10^{10}$ \cite[\S1]{OS}.

Following Kaplansky \cite[\S1]{OS}, call a non-negative integer
\emph{eligible} for $P$ if $P$ represents it modulo every positive integer,
equivalently over every $\Z_p$ by compactness and the Chinese remainder
theorem. An \emph{eligible exception} has no integral representation.
For example, the other class in the genus of Ramanujan's form has
representative $2x^2+2y^2+3z^2-2xz$, which takes the value 3 at $(0,0,1)$.
Thus 3 is eligible. Yet $10z^2\le3$ forces $z=0$, and 3 is not a sum of two squares.

\begin{theoremAx}
For $x^2+y^2+10z^2$ the ineligible non-negative integers are precisely
$4^a(16b+6)$ with $a,b\in\Z_{\ge0}$. Its eligible exceptions are
\[
3,7,21,31,33,43,67,79,87,133,217,219,223,253,307,391,679,2719.
\]
\end{theoremAx}

A positive definite integral form is \emph{regular} if it represents
every eligible integer. We allow odd cross coefficients and call a form
\emph{primitive} if its coefficients have gcd one. For $r\in\Z_{>0}$,
$rP$ represents $n$ over every $\Z_p$ precisely when $r\mid n$ and
$P$ represents $n/r$ over every $\Z_p$. The same holds over $\Z$,
so $rP$ is regular if and only if $P$ is.

\begin{theoremBx}
The fourteen forms in Table~\ref{tab:lo} are regular.
\end{theoremBx}

\emph{Consequence for the classification.}
Jagy, Kaplansky and Schiemann \cite[\S\S1,3, Tables 1--2 and Added in proof]{JKS}
announced an exhaustive list of 913 distinct primitive classes and
reported proofs for 891. Oh \cite[\S3 and Tables 4.1--4.2]{Oh}
proved eight of the remaining 22 regular. Lemke Oliver
\cite[Thm.~1.1]{LO} proved Theorem B under the generalised Riemann
hypothesis (GRH). Our proof is independent of the enumeration.

Taking exhaustiveness, distinctness and the 891 earlier cases as given,
we obtain exactly 913 primitive regular positive definite integral
ternary classes up to $\mathrm{GL}_3(\Z)$. Doyle et al.\
\cite[p.~2]{DMPW} report that they could not locate the promised detailed account.

\begin{thmC}[Kaplansky's conjecture]
The forms $K_1=x^2+y^2+7z^2$ and $K_2=x^2+2y^2+2yz+4z^2$ have the
same ineligible non-negative integers, namely $7^{2a+1}(7b+c)$ with
$a,b\in\Z_{\ge0}$ and $c\in\{3,5,6\}$. The eligible exceptions for
$K_j$ are $49^a u$ with $a\in\Z_{\ge0}$ and $u$ in the corresponding list.
\[
\begin{aligned}
K_1\colon\quad &3,6,14,19,22,31,51,55,66,94,139,142,154,159,166,214,235,283,\\
 &322,406,439,534,559,595,651,670,714,874,946,1435,1726,2086,\\
 &2131,2170,2310,2419,2506,3262,3346,3559,4759,4879,6034,6643,\\
 &8554,9814,10591,13699,13846,20734,24514,50155,73906.\\
K_2\colon\quad &7,10,79,259,1771.
\end{aligned}
\]
\end{thmC}

\begin{thmD}[Rouse's Conjecture 1, first two forms]
Each of $x^2+2y^2+5z^2+xz$ and $x^2+3y^2+6z^2+xy+2yz$ represents
every positive odd integer.
\end{thmD}

\begin{thmE}[Hanusa--Nath conjecture]
A positive integer $n$ has a self-conjugate partition with no hook
length divisible by 6 if and only if $n\notin\{2,12,13,73\}$.
\end{thmE}

\begin{thmF}[Bordignon and Cherubini's Conjecture 1.2, $Q_{5b}$]
The form $x^2+2y^2+yz+7z^2$ represents every positive integer prime to 5.
\end{thmF}

We use two zero theorems.
\begin{enumerate}[label=(H\arabic*),leftmargin=3em]
\item For every primitive odd quadratic character the zeros of the
completed Dirichlet $L$-function lie on $\Re w=1/2$. Alp\"oge and
Anthropic's Claude released a Lean proof of Dirichlet GRH on
20 November 2026 \cite{AC}. The joint certification in \cite{FRO}
concerns ordinary RH.
\item For every elliptic curve $E/\Q$ of conductor $N_E$, all zeros of
$(\sqrt{N_E}/(2\pi))^w\Gamma(w)L(E,w)$ lie on $\Re w=1$.
This applies to each quadratic twist. We use OpenAI's written
Theorem~1.1 \cite{OAI}, whose elliptic case the accompanying Lean
documentation reports as formalised within the rank argument.
\end{enumerate}
We identify the twists in the conditional proofs of Ono and Soundararajan,
Chandee, Lemke Oliver, Reinke, Rouse, Hanson and Jameson, and Bordignon
and Cherubini. We verify the Hecke systems and recompute the bounds and finite tests.

\section{The zero theorems used in the proofs}

At an eligible positive index a failure of representation means that
the cusp coefficients cancel the positive genus average. We compare
their sizes using the class number formula and Waldspurger's theorem.

For $P(\mathbf x)=\mathbf x^t A\mathbf x/2$ with Hessian $A$, let $M$
be the least positive integer for which $MA^{-1}$ is integral with even
diagonal. Call $\ell$ good if $\ell\nmid M$. By the theta transformation
law the theta series has weight $3/2$ on $\Gamma_0(M)$ and character $\eta=(s/\cdot)$ on
units, where $s$ is the squarefree part of $\det(A)/2$.
For a positive squarefree index $m$ put
\[
 D=\disc\Q(\sqrt{-sm}),\quad d=|D|,\quad
 \chi=\leg{D}{\cdot},\quad L_E(w)=L(E^{D},w),\quad
 R=\frac{|L_E(1)|}{L(1,\chi)^2}.
\]
Here $E^D$ is the quadratic twist of $E$ and $Q$ its conductor.
The weight-two newforms have trivial character. The number in each
Cremona label \cite{Cr} gives the base conductor $N_E$.

\begin{center}\small
\setlength{\tabcolsep}{2.9pt}\begin{tabular}{@{}clccll@{}}
\toprule
 & Source & $M,s$ & Base curve & Zeros & Twist data\\
\midrule
A & \cite[Thm.~3]{OS}, \cite[\S4]{Ch} & $40,10$ & 20a & H1, H2 & \S4\\
Count & \cite[\S\S1,3 and Added in proof]{JKS}, \cite[\S3]{Oh} & -- & -- & none & --\\
B & \cite[Thm.~1.1, Tables 2.1--2.2]{LO} & Table~\ref{tab:lo} & Table~\ref{tab:lo} & H1, H2 & $D$ above, \S2.1\\
C & \cite[Thm.~6]{Re}, \cite[\S4]{Ch} & $28,7$ & 14a & H1, H2 & \S6\\
D & \cite[Thm.~7, first two forms]{Ro} & $152,38$ and $248,62$ & 38b, 62a & H1, H2 & \S7\\
E & \cite[Thms.~2--3, Cor.~4]{HJ} & $96,1$ & 24a & H1, H2 & \S8\\
F & \cite[Thms.~1.8--1.9, $Q_{5b}$]{BC} & $220,55$ & 55a & H1, H2 & \S9\\
\bottomrule
\end{tabular}
\end{center}

We use H1 to bound $L(1,\chi)$ from below and H2 to bound $|L_E(1)|$
from above. B requires both curves in each of the last two rows of
Table~\ref{tab:lo}. Sections 4--9 retain the cited algebraic reductions.
Section 3 replaces the conditional estimates, including the off-axis
argument in \cite[\S\S6--10]{OS}. Thus the modular $L$-function hypotheses
in \cite[Thm.~1.1]{LO} and \cite[Thm.~3]{HJ} reduce here to the indicated
elliptic twists. We use neither Theorem 1.2 nor Theorem 1.3 of \cite{LO}.

\subsection{Primitive factors}
Let $f_E=\sum a_nq^n$ be the normalised newform. The series with
coefficients $a_n\chi(n)$ has the Euler factors of $E^D$ at $p\nmid D$.
At $p\mid D$ its factor is 1. This is correct at a good prime of $E$,
but twisting 99b by $-3$ leaves multiplicative reduction at 3.
An imprimitive symbol can suppress further factors. If the full factors
at the suppressed primes $p\in S$ are $P_p(p^{-w})^{-1}$, then
\[
 L_{\rm partial}(1)=L(E^D,1)\prod_{p\in S}P_p(p^{-1}).
\]
In our comparisons these factors are fixed within a local class and
positive by Hasse's bound and the bad reduction formulae. We use
complete twists both in \S3 and in computing central values.

Put $v=v_p(N_E)$ and $e=v_p(d)$. For $e=0$ keep $v$ and multiply
the trace by $\chi(p)$. For $e>0$ and $v\ne2e$ the twisted exponent is
$\max(v,2e)$ and the trace is zero. Indeed, for good or multiplicative
reduction a ramified twist has no inertia invariants and Swan conductor
$2(e-1)$. For additive reduction the original inertia invariants vanish.
On an auxiliary $\ell$-adic Tate module, $\ell\ne p$, the wild image
is finite of determinant one. A nonidentity matrix in it has no
eigenvalue 1. Hence the codimension of the fixed space is two up to the
last positive upper break and zero beyond it. The Swan conductor $v-2$
gives break $(v-2)/2$ for $v>2$. The quadratic character has break $e-1$,
with zero denoting the tame case. Just above the smaller of two unequal
breaks only the more ramified action remains, with no fixed vectors.
This gives the asserted exponent and trace.

For $v=2e>0$ Tate's algorithm \cite{Ta} gives the following data for
representative twists $D_*$. Use only $v_p(Q_*)$ and multiply the trace
by the unramified sign of $D/D_*$ at $p$. At 2 the unit residues 1 and
5 modulo 8 give signs $+1$ and $-1$ respectively. To form $Q$, start
with $d^2$ and replace its exponent at each $p\mid M$ by the one just found.
\[
\begin{array}{c|rrrrrrrrr}
E&48\mathrm a&99\mathrm b&225\mathrm b&225\mathrm b&225\mathrm c&225\mathrm c&1176\mathrm h&288\mathrm e&504\mathrm d\\
p&2&3&3&5&3&5&7&3&3\\
D_*&-4&-3&-3&5&-3&5&-7&-3&-3\\
Q_*&24&33&225&225&75&45&1176&288&504\\
a_p&0&-1&0&0&1&-1&0&0&0
\end{array}
\]
We say that $m$ and $m_0$ are in the same \emph{local class} if
$m/m_0$ is a square in $\Q_p$ for every $p\mid M$. A subscript 0
denotes data at $m_0$. For squarefree indices in one class put $z=m/m_0$.
At the level primes the twists are locally isomorphic. Elsewhere each
prime added to $m_0$ contributes exponents 1 and 2 to $d$ and $Q$,
and removing a prime reverses this change. Hence $d=zd_0$ and $Q=z^2Q_0$.

\section{An explicit comparison}\label{sec:bound}

We need an upper bound for $\log R$ whose slope in $\log m$ is less
than $1/2$. Use $x=1250$, $y=10000$, $\lambda=1/2$ and write
$X=\log x$, $Y=\log y$, $W_{\xi}(n)=(1-\log n/\log \xi)_+$. Put
\[
 B=\frac{1/Y+2/(\sqrt y\,Y^2)}{1-2(1+1/\sqrt y)/Y},\qquad
 H_\chi(1)=\tfrac12(\log(d/\pi)-\gamma),
\]
where $\gamma$ is Euler's constant. For a local factor
$\prod_i(1-\alpha_i p^{-w})^{-1}$ of the twisted curve write
$A_{p,k}=\sum_i\alpha_i^k$.

\begin{lemma}\label{lem:bound}
Suppose $L_E(1)\ne0$. With $n=p^k$ in the double sum, we have
\begin{align}
 \log R&\le C_E+2(B-1/Y)H_\chi(1)+B\pi^2/(12Y)+S,\label{eq:bound}\\
 C_E&=\frac{1+\lambda}{X}\left(\log\frac{\sqrt Q}{2\pi}-\gamma\right)
 +\frac{(\lambda+\lambda^2/2)\pi^2}{6X^2}
 +\frac{e^{-\lambda}}{(x-1)X^2},\notag\\
 S&=\sum_{p}\sum_{k\ge1}
 \frac{A_{p,k} n^{-\lambda/X}W_x(n)
       -2\chi(p)^k(1+B\log n)W_y(n)}{kn}.\notag
\end{align}

\end{lemma}

\begin{proof}
We follow \cite[Thm.~2.1 and Prop.~4.1]{Ch} with the actual gamma
factors. After translation to centre $1/2$, the real gamma shifts are
$1/2,3/2$ for the curve and 1 for the odd character. The normalised
inverse roots have modulus at most one. Both completions are entire of
order one. In the original variable write $c$ for the centre. For
real $u>c$ put $F=-L'/L$ and $G_L(u)=\sum_\rho\Re(1/(u-\rho))$,
counting zeros of the completion with multiplicity. Write $H_L$ for
the logarithmic derivative of the factors completing $L$, so
\[
 H_E(u)=\log(\sqrt Q/(2\pi))+\psi(u),\qquad
 H_\chi(u)=\tfrac12\{\log(d/\pi)+\psi((u+1)/2)\},
\]
where $\psi=\Gamma'/\Gamma$. In the Hadamard product remove the
central factor $(w-c)^r$ and pair the other zeros about $c$. Reflection
makes the remaining logarithmic derivative vanish at $c$, so there is
no constant term beside the paired fractions. Restoring $r/(w-c)$ gives
$F=H_L-G_L$.

Write $\Lambda_L(n)$ for the Dirichlet coefficients of $F$.
With $Z=\log \xi$, Chandee's Lemma 2.4 reads
\[
 F(u)=\sum_{n\ge2}\Lambda_L(n)n^{-u}W_{\xi}(n)-F'(u)/Z
             +(U_L(u)+T(u))/Z,\qquad
 U_L(u)=\sum_\rho\frac{\xi^{\rho-u}}{(\rho-u)^2}.
\]
In $T$ the same sum runs over the trivial zeros $-j$ for the curve
and $-1-2j$ for the character, $j\ge0$. The identity extends to
$\Re u>c$ since the quadratic denominators and order one give locally
uniform convergence of both zero sums. At $u_0=c+h$, $h>0$, H1 or H2 gives
\[
 |U_L(u_0)|\le \xi^{-h}G_L(u_0)/h,\qquad
 \int_{u_0}^\infty |U_L(u)|\,du\le \xi^{-h}G_L(u_0)/(hZ).
\]
The denominators increase in modulus for $u\ge u_0$. Integrating
and using $F(\infty)=0$ gives
\[
 \log|L(u_0)|=\sum_{n\ge2}\frac{\Lambda_L(n)W_\xi(n)}{n^{u_0}\log n}
 +\frac{F(u_0)}Z+\frac1Z\int_{u_0}^\infty(U_L+T)(u)\,du .
\]

For $\chi$ take $\xi=y$, $u_0=1$. Then $H_\chi'(1)=\psi'(1)/4=\pi^2/24$
and $|G_L'(1)|\le2G_L(1)$ term by term. Using the lower estimate for
$U_L$ and $T\ge0$ in the unintegrated identity gives
\[
 (1-2(1+1/\sqrt y)/Y)G_L(1)
 \le H_\chi(1)+\pi^2/(24Y)-\sum_{n\ge2}\Lambda_\chi(n)W_y(n)/n .
\]
The coefficient on the left is positive. In the integrated lower
bound the coefficient of $G_L(1)$ is $-1/Y-2/(\sqrt y\,Y^2)$.
Substituting gives
\[
 \log L(1,\chi)\ge
 \sum_{n\ge2}\frac{\Lambda_\chi(n)W_y(n)}{n}
       \left(\frac1{\log n}+B\right)
 +(1/Y-B)H_\chi(1)-B\pi^2/(24Y).
\]

For the curve take $\xi=x$, $h=\lambda/X$ and add
$\int_1^{1+h} F(u)\,du$ to the integrated formula.
Here $G_L(1)=0$ by continuity since $L_E(1)\ne0$. For each zero
$1+i\gamma_\rho$ and $0\le t\le h$ we have
$t/(t^2+\gamma_\rho^2)\ge t/(h^2+\gamma_\rho^2)$.
Thus $\int_0^h G_L(1+t)\,dt\ge hG_L(1+h)/2$.
The resulting coefficient of $G_L(1+h)$ is at most
$(e^{-\lambda}/\lambda-1-\lambda/2)/X<0$.
Bounding the trivial-zero denominators below by 1 gives
$X^{-1}\int_{1+h}^\infty x^{-u}(1-x^{-1})^{-1}\,du=e^{-\lambda}/((x-1)X^2)$.
The other two terms bound $H_E(1+h)/X+\int_1^{1+h} H_E(u)\,du$
since $\psi(1+t)\le-\gamma+\pi^2t/6$ by the series for $\psi'$.
Subtracting twice the Dirichlet lower bound proves \eqref{eq:bound}.
\end{proof}

At a level prime use the complete factor from \S2.1. At each other
prime maximise the sum over all its powers together, using one
$b\in\{0,1,-1\}$ for $\chi(p)$ and $b^k A^{\rm base}_{p,k}$ for
$A_{p,k}$. The maxima need not come from a common character.
For $E_i$ denote the resulting bound by $\mathcal B_i(d,Q)$.
Under $(d,Q)\mapsto(zd,z^2Q)$ its slope in $\log z$ is
\begin{equation}\label{eq:slope}
 \beta=(1+\lambda)/X+B-1/Y.
\end{equation}
Here $B=0.1393774731\ldots$ and $\beta=0.2411560166\ldots$.
For a central zero $R=0$. Otherwise the majorants of $R/\sqrt m$
and of the ratio in \eqref{eq:ratio} decrease as $z^{\beta-1/2}$
and $z^{\beta/2-1/4}$ respectively. Their formulae extend to real
$z>0$, so the cutoff need not belong to the class.

\section{Ramanujan's form}\label{sec:os}

Every eligible positive integer is represented by some class of the
genus. By \cite[\S1]{OS} the other class has representative
$2x^2+2y^2+3z^2-2xz$. For an even value $z=2w$, giving
$(x-w+y)^2+(x-w-y)^2+10w^2$. Thus Ramanujan's form represents all
eligible even integers. The argument for $10n+5$ in \cite[\S1]{OS}
removes the odd multiples of 5. Theorem 1 there removes the remaining
nonsquarefree indices (see also Benham--Hsia and Hsia--J\"ochner cited there).

Write $r_P$ for the representation number of $P$ and put
$4a=r_{x^2+y^2+10z^2}-r_{2x^2+2y^2+3z^2-2xz}$.
For squarefree $m$ prime to 10 every representation is primitive.
At a miss the first count vanishes, so \cite[Cor.~1]{OS} gives
$h(D)^2=16a(m)^2$ with $h$ the field class number. Here $D=-40m$
and $Q=d^2$ by \cite[Prop.~2]{OS} and \S2.1. Take the references
\[
 1,3,7,13,19,21,31,33.
\]
These realise the four odd residues modulo 8 crossed with both
signs at 5. Put
\[
 P_0=\frac{\sqrt{m_0}L_{E,0}(1)}{4a(m_0)^2}.
\]
We check $a(m_0)\ne0$ and $P_0>0.7191$ in \S10.1.
By \eqref{eq:wald}, $L_E(1)=4P_0a(m)^2/\sqrt m$.
Substituting $h(D)=\sqrt d\,L(1,\chi)/\pi$ gives at a miss
\begin{equation}\label{eq:os}
 R=10P_0\sqrt m/\pi^2.
\end{equation}
At the cutoff $3\cdot10^7$ the logarithm on the right exceeds $8.2917$,
whereas $\mathcal B<7.8991$. By \eqref{eq:slope} the gap increases.
The finite test in \S\ref{sec:checks} now gives Theorem A.

\section{The last fourteen regular forms}\label{sec:regular}

Labels and order follow \cite[Tables 2.1--2.2]{LO}. We give the JKS
numbers from \cite[Tables 1--2]{DMPW} and the indices in \cite[\S3]{Oh}.
The latter omit precisely Oh's eight cases $6,11,17$--$22$.
The tuple $[a,b,c,d',e,f]$ denotes $ax^2+by^2+cz^2+d'yz+exz+fxy$.

For 224 we take $6.7\cdot10^6$, above both $6.108\cdot10^6$ in
\cite[\S2.2]{LO} and the rounded table entry. For 4536 the rounded
constants of \cite[\S2.3]{LO} give
$(7.743/0.595)^{1/0.126}\simeq6.98849\cdot10^8$, above the text's
$6.918\cdot10^8$ but below the table's $7\cdot10^8$. We prove bounds
at our cutoffs directly.

\begin{table}[ht]
\caption{Projection prime $\ell$ for $T(\ell^2)$, inclusive test limit
$T$ and strict upper bound $V$ for $\sum_i|C_i|/G$ at reduced indices
$t^2m\ge T$.}\label{tab:lo}
\centering\small\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}rrrlrrlrrr@{}}
\toprule
Label & JKS & Oh & Coefficients & $M$ & $s$ & Curves & $\ell$ & $T$ & $V$\\
\midrule
224&226&16&$[3,6,14,4,2,2]$&896&14&32a&3&6\,700\,000&0.579\\
240&787&1&$[1,5,13,2,1,1]$&960&15&48a&7&6\,700\,000&0.536\\
297&800&2&$[1,6,13,3,1,0]$&396&33&99b&5&270\,000\,000&0.260\\
405&813&3&$[2,5,11,2,2,1]$&540&5&27a&7&11\,000&0.824\\
720&839&4&$[3,5,15,3,3,3]$&960&5&48a&7&22\,000\,000&0.446\\
1125&857&5&$[1,10,29,5,1,0]$&900&5&225b&7&380\,000\,000&0.404\\
1620&872&7&$[5,8,11,-4,1,2]$&2160&5&27a&7&850\,000\,000&0.230\\
3375&890&10&$[2,15,32,15,1,0]$&900&15&225c&7&830\,000\,000&0.237\\
8232&907&13&$[5,13,33,-6,3,1]$&4704&42&1176h&5&720\,000&0.730\\
10125&909&14&$[9,11,29,-4,3,6]$&900&5&225b&7&94\,000&0.843\\
24696&913&15&$[11,15,39,-3,6,3]$&4704&14&1176h&5&2\,400\,000&0.607\\
\addlinespace[3pt]
2160&878&8&$[5,9,15,9,3,3]$&2880&15&48a&7&6\,700\,000&0.600\\
2592&884&9&$[5,9,17,6,5,3]$&1152&2&32a, 288e&5&24\,000\,000&0.592\\
4536&896&12&$[5,9,27,0,3,3]$&2016&14&56a, 504d&11&700\,000\,000&0.368\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Reduction of the indices}
Removing a square can destroy eligibility. For eligible $n>0$ with
squarefree part $m$, put
\[
 e_p=\min\{v_p(P(x)):x\in\Z_p^3,\ P(x)/n\in\Q_p^{\times2}\},
 \qquad t=\prod_{p\mid M}p^{\lfloor e_p/2\rfloor}.
\]
A local representation gives $e_p\le v_p(n)$ and the square class
fixes the parity. Hence $v_p(t^2m)=e_p$. The quotient of $t^2m$ by a
minimising value is a unit square, so scaling gives a local representation.
Away from $M$ the nonsingular ternary space over $\mathbb F_p$ contains
a hyperbolic plane. Every residue, including zero, therefore lifts from
a nonsingular solution. It suffices to represent $t^2m$, since
$n/(t^2m)$ is an integer square.

Take $n=16=P(0,1,-1)$ in row 224. Then $m=1$ and $e_7=0$. A smaller
dyadic valuation would require a value $1\bmod8$ or $4\bmod32$.
Every odd value is $3\bmod4$. For a multiple of 4, $x$ is even and
$y,z$ have like parity. If both are even, dividing the vector by 2
excludes $4\bmod32$ by the odd-value test. If both are odd, substitution
modulo 32 gives only $0,12,16,24,28$. Thus $e_2=4$ and $t=4$.

A minimiser is primitive since division by $p$ would lower the valuation
by two in the same class. Normalise its first unit coordinate to 1,
changing the value by a unit square. For $i=0,1,\ldots$ enumerate
modulo $p^i b_p$, with $b_2=8$ and $b_p=p$ otherwise, recording the
classes of values of valuation $i$. Stop when all classes occur or no primitive
value vanishes modulo $p^{i+1}$. This terminates in every row.
Higher valuations of the same parity follow by scaling. We discard exactly the classes
never attained. For 4536 this leaves $7\cdot4\cdot4=112$ of the
$8\cdot4\cdot4=128$ classes at $2,3,7$.

\subsection{Comparing coefficients}
Write the representation number as $G(n)+\sum_i C_i(n)$.
Here $G$ is the genus average weighted by inverse automorphism orders
and the $C_i$ are coefficients of cusp forms with the respective
good eigenvalues of the curves in Table~\ref{tab:lo}. In \S\ref{sec:cert}
we verify this decomposition of Lemke Oliver \cite[\S\S2.2--2.3]{LO}.

Fix a local class of squarefree parts after reduction to $t^2m$.
Choose a squarefree reference $m_0$ in it, with theta index $t^2m_0$.
Siegel's genus formula as in \cite[\S2.1]{LO} gives, with $z=m/m_0$,
\begin{equation}\label{eq:genus}
 \frac{G(t^2m)}{G(t^2m_0)}
 =\sqrt z\,\frac{L(1,\chi)}{L(1,\chi_0)} .
\end{equation}
Indeed the real density scales by $\sqrt z$ and the level-prime
densities agree by unit scaling. At $p\nmid M$ the density is
$(1-p^{-2})/(1-\chi(p)/p)$. For $p\nmid m$ the count modulo $p$
is $p^2+p\chi(p)$ by diagonalising and summing the quadratic character.
For $p\mid m$ the $p^2-1$ nonzero zeros lift nonsingularly and the
zero vector cannot lift to valuation one. The factors at $p\mid M$
missing from the good-prime product for $L(1,\chi)$ agree at both indices.
At a local solution of positive norm the gradient $Ax$ is nonzero
over $\Q_p$. The local implicit function theorem gives positive density.

Section~5.4 gives the simultaneous choice of references and the
vanishing test. For a component with $C_i(t^2m_0)\ne0$ we verify $L_{E_i,0}(1)>0$.
Waldspurger's Corollaire 2 and its proof \cite[pp.~483--484]{Wa} give
\begin{equation}\label{eq:wald}
 |C_i(t^2m)|=|C_i(t^2m_0)|\,z^{1/4}
          \sqrt{|L_{E_i}(1)|/L_{E_i,0}(1)} .
\end{equation}
Indeed, by \S\S5.3--5.4 the series $U(t^2)C_i$ with coefficients
$b(n)=C_i(t^2n)$ is cuspidal of level $M$ and character $\eta$, with
the good eigenvalues of $f_{E_i}$. It is nonzero since $b(m_0)\ne0$.
Take $k=3$, $n_1=m$, $n_2=m_0$, $\varphi_0=f_{E_i}$ in that corollary.
The nonzero eigenspace gives Waldspurger's first local hypothesis by
his Proposition~2 (Flicker). His proof at the top of p.~484 dispenses
with the second when $m/m_0$ is a square in $\Q_2$.

Squarefreeness gives equal valuations at every $p\mid M$. After
cancellation the numerator and denominator of $m_0/m$ are units modulo
$M$, and the fixed character satisfies $\eta(m_0/m)=1$ by the local
square conditions. In Waldspurger's notation
$\eta_0(j)=\eta(j)(\frac{-1}{j})$ on units. Thus $\eta_0^{-1}\chi_m$,
where $\chi_m$ is the quadratic character of $m$, twists by $-sm$,
of fundamental discriminant $D$. The representation twist at $1/2$
gives the full $L(E_i^D,1)$ in our normalisation. Hence
\[
 b(m)^2 L_{E_i,0}(1)\sqrt{m_0}=b(m_0)^2 L_{E_i}(1)\sqrt m .
\]
The coefficients are real. Division by the positive reference value and
absolute square roots give \eqref{eq:wald}, even for a central zero.
By the proportionalities in \S5.3 the same comparison applies in
\S4 with $b=a$ and \S6 with $b=a_7$, both with $t=1$.

For $t^2m\ge T$ divide \eqref{eq:wald} by \eqref{eq:genus}, apply
\eqref{eq:bound} and use \eqref{eq:slope} to evaluate each decreasing
majorant at $z_*=T/(t^2m_0)$. This bounds $\sum_i|C_i|/G$ by
\begin{equation}\label{eq:ratio}
 \sum_i\frac{|C_i(t^2m_0)|}{G(t^2m_0)}
 \frac{L(1,\chi_0)}{\sqrt{L_{E_i,0}(1)}}
 \frac{\exp(\mathcal B_i(z_* d_0,z_*^2 Q_{i,0})/2)}{z_*^{1/4}}.
\end{equation}
Within each class omit identically zero components and add the remaining
bounds. The maximum of these sums is below the tabulated $V<1$.
Thus the genus term dominates. Section~10.2 covers the remaining indices.

\subsection{Identifying the cusp forms}\label{sec:cert}
For a good prime $\ell$ the operator $T=T(\ell^2)$ sends the
coefficient sequence $a(n)$ to
\[
 a(\ell^2n)+\leg{-sn}{\ell}a(n)+\ell a(n/\ell^2).
\]
Non-integral subscripts give zero. The constant term is multiplied by
$\ell+1$. For $n>0$ the density $\alpha$ at $\ell$ satisfies
$\alpha(\ell^2n)=1-\ell^{-2}+\ell^{-1}\alpha(n)$ by separating primitive
vectors from multiples of $\ell$. With the values at valuations 0 and 1
from \S5.2 this gives
\[
 \ell\alpha(\ell^2n)+\leg{-sn}{\ell}\alpha(n)
 +\mathbf1_{\ell^2\mid n}\alpha(n/\ell^2)=(\ell+1)\alpha(n),
\]
omitting the last summand unless integral. Multiplying $n$ by $\ell^2$
scales the real density by $\ell$ and preserves all other finite densities.
Thus the genus average has eigenvalue $\ell+1$.

The span of the theta series in the genus is stable under $T$.
For each of the $\ell+1$ isotropic lines modulo $\ell$ in a lattice
$\Lambda$ of the genus, lift a generator to $v$ with $\ell^2\mid P(v)$
by nonsingularity. With $B_P$ the polar form, take the neighbour
\[
 \{x\in\Lambda:B_P(x,v)\equiv0\bmod\ell\}+\Z v/\ell .
\]
It is integral, unchanged away from $\ell$ and unimodular of the same
determinant at $\ell$, hence in the genus. Summing the neighbour
series counts vectors outside $\Lambda$ with multiplicity one.
Multiplication by $\ell$ identifies them with vectors of norm
$\ell^2n$ nonzero modulo $\ell$, which determine their line.
Conversely, write such a vector as $av+\ell y$ with $\ell\nmid a$.
Since $\ell^2$ divides both norms $P(av+\ell y)$ and $P(v)$, we have
$\ell\mid B_P(v,y)$. Division by $\ell$ thus gives a vector in the
neighbour outside $\Lambda$. The outside count is $a(\ell^2n)-a(n)$.
For a lattice vector nonzero modulo $\ell$ the perpendicular plane has
$1+(-sn/\ell)$ isotropic lines, one in the tangent case. For a vector
zero modulo $\ell$ all lines count. The inside count is therefore
$(1+(-sn/\ell))a(n)+\ell a(n/\ell^2)$. Their sum gives $T$.

For each row we compute the matrix of $T$ on the target $\theta$ and
the auxiliary series in \code{theta.py}, all of level $M$ and character
$\eta$. We check independence and the matrix identities over $\Q$ from
index zero through
\[
 b(L)=\left\lfloor I(L)/8\right\rfloor,\qquad
 I(L)=L\prod_{p\mid L}(1+1/p),\qquad L=M,
\]
The fourth power of a difference has weight six and trivial character.
Vanishing through $b(M)$ gives order at least $4(b(M)+1)>I(M)/2$,
forcing equality by valence. For the proposed distinct eigenvalues on
the target we form
\[
 \theta_\lambda=\prod_{\mu\ne\lambda}\frac{T-\mu}{\lambda-\mu}\,\theta .
\]
We check $\theta_\lambda\ne0$, $T\theta_\lambda=\lambda\theta_\lambda$
and $\sum_\lambda\theta_\lambda=\theta$. Stability puts the projections
in the genus span irrespective of the auxiliary genera.

The first eleven genera have size two and the last three size three
\cite[Tables 2.1--2.2]{LO}. Except for 2160 the projections therefore
span the genus space, with distinct eigenvalues. Thus each
eigenline is preserved by every good Hecke operator, by commutation.
For 2160 take the ordered basis $(\theta,\theta_1,\theta_2)$, target
first, writing images in rows. Both auxiliary lattices lie in the genus.
For their Hessians $A_i$ and target Hessian $A$, \code{lifts.py} gives
integral $P_i$ with $P_i^tAP_i=49A_i$, $\det P_i=-343$. Away from 7
use the isometry $P_i/7$. At 7 unimodular lattices of equal rank and
determinant square class are isometric. The three independent series
therefore span. The matrices are
\[
 T(7^2)=\begin{pmatrix}4&2&2\\4&2&2\\4&2&2\end{pmatrix},\qquad
 T(11^2)=\begin{pmatrix}4&4&4\\8&4&0\\8&0&4\end{pmatrix}.
\]
The target projections $(1/2,1/4,1/4)$ and $(1/2,-1/4,-1/4)$ have
eigenvalues $8,0$ at 7 and $12,-4$ at 11. The line of eigenvalue 4
at 11 is absent from the target. The simple spectrum at 11 again gives
simultaneous eigenlines.

The $\ell+1$ line contains the genus average and its constant term one
fixes the scale. Each other projection has constant term zero, so is
a linear combination of genus differences and hence cuspidal.
For A, C (use $K_1$) and D--F the genera have size two
\cite[\S1]{OS}, \cite[p.~19]{Re}, \cite[\S6]{Ro},
\cite[\S4]{HJ}, \cite[\S11.3]{BC}. We check directly
through $b(M)$ that
\[
 C=\frac{(\ell+1)\theta-T\theta}{\ell+1-a_\ell},
 \qquad TC=a_\ell C ,
\]
where $\theta$ is the target series and $a_\ell$ the indicated curve
trace. Use $\ell=3$ except in E, where $\ell=5$. The lift table
witnesses $C\ne0$, so the same dimension argument applies. Comparing
at 1 in A and at 2 for $K_1$ gives $C=8a/3$ and $C=4a_7/3$ respectively.

At a good prime each unary theta basis vector has eigenvalue
$\psi(\ell)(1+\ell)$ of modulus $\ell+1$ for a character $\psi$
\cite[Thm.~1 and Lemma~2.1]{Pu}. Since $\eta$ is quadratic, $T$ is
self-adjoint. Our cusp eigenvalues have modulus at most
$2\sqrt\ell<\ell+1$, giving orthogonality to the unary space.

For each $C$ choose squarefree $u$ with $C(u)\ne0$. The Shimura lift
has weight two, trivial character and level $M/2$. Its coefficients are
\[
 A_u(n)=\sum_{\substack{j\mid n\\(j,M)=1}}
 \leg{-su}{j} C\bigl(u(n/j)^2\bigr).
\]
It is cuspidal and intertwines good operators even at primes dividing $u$
\cite[Thm.~2 and Props.~3.1--3.2]{Pu}.

For the normalised newform $f_E$ of conductor $N_E$ we check
\[
 \frac{1}{C(u)}\sum_{n\ge1} A_u(n)q^n
 =\sum_{r\mid M/(2N_E)} c_r f_E(r\tau),\qquad c_1=1,
 \quad q=e^{2\pi i\tau}.
\]
By weight-two valence it suffices to compare through $\lfloor I(M/2)/6\rfloor$. Each summand
on the right has eigenvalue $a_p(E)$ at $p\nmid M$, so intertwining
and nonvanishing identify all good eigenvalues of $C$. For 2160 we get $u=5$,
$C(5)=-1$ and $f_{48\mathrm a}(\tau)+f_{48\mathrm a}(3\tau)$.
The supplement lists all 22 identities.

\subsection{Vanishing on a local class}
Write $U(h)g=\sum a(hn)q^n$ for $g=\sum a(n)q^n$.
Waldspurger compares coefficients of $U(t^2)C_i$ at $m$. For the
vanishing test put $r=\gcd(m,\operatorname{rad} M)$ and $u=m/r$.
The same coefficient occurs at the unit $u$ in $U(t^2r)C_i$.

For $h=t^2r$ supported on $M$ with $r$ squarefree, $U(h)g$ has level
$N=\lcm(M,4r)$ and character $\psi=\eta\cdot(r/\cdot)$, the product of
$\eta$ and the symbol $(r/\cdot)$. Indeed,
$U(h)g=h^{-1}\sum_{j\bmod h}g((\tau+j)/h)$. For
$\left(\begin{smallmatrix}a&b\\c&d\end{smallmatrix}\right)\in\Gamma_0(N)$
translations act trivially and otherwise we may take $c>0$ by a sign
change. Since $(a+jc,h)=1$ and $ad-bc=1$, the substitution
$j'\equiv(b+jd)/(a+jc)\bmod h$ permutes the residues. The matrix
acting on $(\tau+j')/h$ is
\[
 \begin{pmatrix}
 a+jc&\dfrac{b+jd-(a+jc)j'}{h}\\[3pt]hc&d-cj'
 \end{pmatrix}\in\Gamma_0(M).
\]
The lower linear factor is $c\tau+d$. In the theta multiplier
$\epsilon_d^{-3}(c/d)^3$, with $\epsilon_d=1,i$ for $d\equiv1,3\bmod4$,
replacing $d$ by $d-cj'$ preserves both factors and $\eta$, since
$4\mid c$ and the conductor of $(c/\cdot)$ divides $c$. The extra
factor from $h$ is $(r/d)$, of conductor dividing $4r\mid N$. In
coordinates at the source and image cusps the substitutions become
upper triangular of positive slope, preserving exponential decay.
For $r=1$ the good Hecke formula commutes with $U(t^2)$ since
$(t,\ell)=1$ and $(t^2/\ell)=1$.

The permitted units $u$ form one coset $\mathcal U$ of the unit
squares modulo $k=8\prod_{p\mid M,\,p>2}p$. With $e(x)=e^{2\pi ix}$
the projection onto this coset is
\[
 \sum_{j\bmod k} w_j (U(t^2r)g)(\tau+j/k),\qquad
 w_j=k^{-1}\sum_{a\in\mathcal U}e(-aj/k).
\]
For units $b$ we have $w_{b^2j}=w_j$ by permuting $\mathcal U$.
At level $L=\lcm(M,k^2)$, with $N\mid L$, take $j'\equiv d^2j\bmod k$.
The corresponding matrix is
\[
 \begin{pmatrix}a+cj/k&b+(dj-aj')/k-cjj'/k^2\\c&d-cj'/k\end{pmatrix}
 \in\Gamma_0(N).
\]
Indeed $k^2\mid c$ gives integrality and $c/k$ is divisible by 8 and
every odd prime of $c$. Thus the multiplier and $\psi$ are unchanged,
and the weights are permuted.

Test all $U(t^2r)C_i$ through $b(N)$. If any coefficient is nonzero,
test the coefficients in $\mathcal U$
through $b(L)$, including nonsquarefree indices. Valence proves vanishing
on the whole coset for a zero result. In each class a finite search
finds a single squarefree $u$ with $G(t^2ru)>0$ and every surviving
component nonzero there. Take $m_0=ru$.

\section{Kaplansky's genus}

Kaplansky tabulated the exceptions below $10^5$. Reinke checked through
$2\cdot10^{12}$ and proved completeness under GRH
\cite[pp.~1, 26, Satz~13 and Thm.~6]{Re}.

If $49\mid K_1$, reduction modulo 7 forces $7\mid x,y$ and then $7\mid z$.
For $K_2$ use $2K_2=2x^2+(2y+z)^2+7z^2$. Since $-2$ is a nonsquare
modulo 7, first $7\mid x,2y+z$ and then $7\mid z,y$. Thus removing 49
preserves representation in both directions, also locally since 7
is a unit elsewhere. After descent \cite[Satz~11 and Thms.~1--3]{Re}
gives the local obstruction and settles eligible multiples of $p^2$
for $p\ne7$ and eligible values $0,1\bmod4$, using earlier work of
Kelley, Pei, Wang and Rosenberger.

It remains to consider squarefree eligible $m\equiv2,3\bmod4$.
Put $2a_7=r_{K_1}-r_{K_2}$. At a miss by $K_j$ the other count is
$2|a_7(m)|$. For $m>7$ this equals $jh(D)$ if $7\nmid m$ and $2jh(D)$
if $7\mid m$ \cite[Korollar~1, p.~35 and proof of Thm.~5]{Re}.
Put $P_*=\sqrt{m_0}L_{E,0}(1)/a_7(m_0)^2$. By \eqref{eq:wald},
$L_E(1)=P_*a_7(m)^2/\sqrt m$. With $P_0=P_*$ and $2P_*/7$ respectively,
the class number formula gives
\[
\begin{array}{c|cccc}
 &d&Q&h(D)^2&R\\ \midrule
 7\nmid m&28m&d^2&4a_7(m)^2/j^2&7j^2P_0\sqrt m/\pi^2\\
 7\mid m&4m/7&7d^2&a_7(m)^2/j^2&2j^2P_0\sqrt m/\pi^2
\end{array}
\]
In both rows $P_0>1.00197$ by \S10.1. The references are
\[
\begin{array}{rll}
 (m,14)&m_0&(k,(m,14))\\ \midrule
 1&3,11,15,159&(7,1)\\
 2&2\cdot\{1,3,5,11,15,17,141,159\}&(14,2)\\
 7&7\cdot\{1,141\}&(49,7)\\
 14&14\cdot\{1,11,15,141\}&(98,14)
\end{array}
\]
Reinke \cite[pp.~39--42]{Re} compares coefficients at $m/(m,14)$.
The last column gives his parameters. The levels are $28,56,28,56$
and the characters are induced by $(4k/\cdot)$. We use
\eqref{eq:wald} at level 28 throughout.

The dyadic classes are $3,7\bmod8$ or $2,6,10,14\bmod16$. For
$7\nmid m$ both signs occur at 7. For $m=7v$ eligibility forces
$(v/7)=1$, so $\chi(7)=(-4v/7)=-1$. Since the trace of 14a at 7 is 1,
both primitive series retain $(1+7^{-w})^{-1}$. The literal symbol
$(-28m/\cdot)$ would suppress it. Reinke uses the field character
\cite[p.~7]{Re}. At $m_0=7$ we have $D_0=-4$, $Q_0=112$, $\chi_0(7)=-1$.
This index serves only as a coefficient reference.

At $2\cdot10^8$ the two upper bounds for $\log R$ are $8.4979$ and
$7.9463$. A miss would require more than $9.2153$ and $7.9625$
respectively, even for $j=1$. The gaps increase by \eqref{eq:slope}.
The finite check and descent by 49 prove Theorem C.

\section{Two forms representing all positive odd integers}

Of Kaplansky's 23 candidates, Kaplansky proved 19 odd-universal and
Jagy a twentieth \cite[p.~3]{Ro}. Denote the forms in Theorem D by
$P_{19},P_{31}$ in order. Rouse also credits Kane with extending the
method of Ono and Soundararajan \cite[p.~43]{Ro}.

By scaling it suffices to consider odd squarefree $m$.
For odd $b>0$ the three-square theorem gives $2b=A^2+B^2+C^2$ with
$A,B$ odd and $C$ even. Thus for $J=x^2+y^2+2z^2$ we have
$b=J((A+B)/2,(A-B)/2,C/2)$. If $p\mid m$, substitute a representation
of $m/p$ by $J$ into the corresponding identity
\cite[p.~21, (10.7) and the next display]{BC},
\[
\begin{aligned}
 P_{19}(x+y-6z,3x+z,-2y)&=19J,\\
 P_{31}(4x+6z,-3x-y+2z,x-2y-z)&=31J.
\end{aligned}
\]
For $p\nmid m$ we have $D=-8pm$ and $Q=d^2$.
Rouse \cite[\S6]{Ro} identifies the two cusp systems with 38b and
62a. For each there are eight classes given by $m\bmod8$ and
$(m/p)$. In \S\S7--9 the indices needing a bound are squarefree, so
$t=1$. Applying $T(\ell^2)-a_\ell$ to $r=G+C$ leaves $(\ell+1-a_\ell)G$.
Since $\ell^2\nmid m$ we obtain
\begin{equation}\label{eq:proj}
 G(m)=\frac{r(\ell^2m)+(\chi(\ell)-a_\ell)r(m)}{\ell+1-a_\ell}
\end{equation}
even if $\ell\mid m$. Compute $C(m)=r(m)-G(m)$. For $P_{19},P_{31}$
and $Q_{5b}$, scanning squarefree $m\le200$ at $\ell=3$ gives a reference
with $G>0$ and $C\ne0$ in each of the $8,8,24$ classes respectively.
Section~10.1 verifies positivity of the reference central values.
For the two odd forms \eqref{eq:ratio} gives less than $0.640$ at
$630\,654$ and $0.555$ at $420\,000$. The finite tests prove Theorem D.

The third form $x^2+3y^2+7z^2+xy+xz$ requires two conjugate
newforms of level 74 with third coefficients $(-1\pm\sqrt5)/2$
\cite[\S6]{Ro}. These coefficients exclude elliptic curves over $\Q$,
so H2 does not cover the two twist families.

\section{Self-conjugate six-cores}

Alp\"oge proved positivity for sufficiently large $n$ with an ineffective
threshold \cite[p.~2]{HJ}. Write $\mathrm{sc}_6(n)$ for the number of
self-conjugate 6-cores of $n$. The corrected identity \cite[Thm.~2]{HJ} is
\[
 12\,\mathrm{sc}_6(n)=r_P(N),\qquad N=24n+35,\quad
 P=3x^2+32(y^2+yz+z^2),\quad n\ge0 .
\]
The cusp system is that of 24a \cite[\S4]{HJ}. Only the good eigenvalues
matter, so no newness at level 48 is required. For squarefree
$N\equiv11\bmod24$ there is one local class at 2 and 3. By \S2.1,
$D=-N$ and $Q=24N^2$, in agreement with \cite[Prop.~7]{HJ} on its
stated progression. This includes the auxiliary reference 11, where
\eqref{eq:proj} at $\ell=5$ gives $G(11)=3$, $C(11)=-3$.
The bound \eqref{eq:ratio} is below $0.712$ at $N=21\,992\,387$.

If $N=mu^2$ with $m$ squarefree and $u>1$, then $(u,6)=1$, so
$u^2\equiv1\bmod24$ and $m\equiv11\bmod24$, possibly $m=11$.
By \eqref{eq:genus}, $G(m)>0$ throughout this class. If $r(m)>0$,
scale by $u$. Otherwise any prime $\ell\mid u$ is good and
\eqref{eq:proj} gives $r(\ell^2m)=(\ell+1-a_\ell)G(m)>0$ by Hasse.
Scale by $u/\ell$. The test $0\le n\le916\,348$ gives exactly
$2,12,13,73$, proving \cite[Conj.~1]{HJ} for positive $n$.
The empty partition accounts for $n=0$.

\section{Integers prime to five}

For a positive integer prime to 5 remove its largest square divisor
and call the squarefree part $m$. For $Q_{5b}$, \cite[Thm.~1.8 and
Table~4]{BC} applies if $11\mid m$ or $m\equiv1\bmod4$.
It remains to treat $(m,55)=1$, $m\equiv2,3\bmod4$.
Bordignon and Cherubini \cite[\S11.3]{BC} identify the cusp system with 55a.
Here $D=-220m$, $Q=d^2$. The dyadic options are $3,7\bmod8$
and $2,6,10,14\bmod16$. The independent signs at 5 and 11 give
$6\cdot2^2=24$ classes. For example, \eqref{eq:proj} at $\ell=3$
gives $G(2)=3$ and $C(2)=2-3=-1$. The bound \eqref{eq:ratio} is
below $0.488$ at $50\,752\,966$. The finite check and scaling prove Theorem F.

\section{Computations}\label{sec:checks}

\subsection{Analytic endpoints}
We count points on the reductions of the models in \cite{Cr}. At a good
prime start with $A_0=2$, $A_1=a_p$ and use $A_k=a_p A_{k-1}-pA_{k-2}$
for $k\ge2$. At multiplicative primes use $a_p^k$ and at additive primes
zero for $k\ge1$. The first columns give $S$ at $(600,2100)$ and
$(1250,10000)$ to six decimals, maximising jointly over the powers of
each prime as in \S3. At each cutoff we round the new upper bound on
$\log R$ up and the lower bound required by a miss down.
\[
\begin{array}{lrrrr}
 & S_{\rm old}& S_{\rm new}&\text{Upper bound}&\text{Lower bound}\\
 \midrule
 \text{Ramanujan}&2.853390&3.385896&7.8991&8.2917\\
 K_j,\ 7\nmid m&3.072068&3.613200&8.4979&9.2153\\
 K_j,\ 7\mid m&3.260907&3.795501&7.9463&7.9625
\end{array}
\]
With the same local maximisation, \cite[(19) and Prop.~4.1]{Ch} at
$(600,2100)$ gives approximately $8.40029,9.05516,8.37014$ in row order.
Only the middle estimate suffices at our cutoffs. We use \eqref{eq:bound}
in all three rows.

For a reference twist with coefficients $a_j$ put
\[
 A(v)=\sum_{j\ge1}a_j e^{-2\pi jv/\sqrt Q}/j .
\]
Split the Mellin integral at $v/\sqrt Q$. The functional equation gives
$L_E(1)=A(v)+\epsilon A(1/v)$. A negative sign forces $L_E(1)=0$
and $A(v)=A(1/v)$. The enclosures at $11/10$ and $10/11$ are disjoint,
so $\epsilon=1$. Their sum overlaps the enclosure for $2A(1)$, which
we use for the bound.

For the divisor function $\tau$, Hasse's bound and multiplicativity give
$|a_j|\le\sqrt j\,\tau(j)\le2j$.
After $J=5(\lfloor\sqrt Q\rfloor+1)$ terms the error in $A(v)$ is
at most $2u^{J+1}/(1-u)$ for $u=e^{-2\pi v/\sqrt Q}$.

We use 36 significant decimal digits. For the three arguments in the
point count the absolute error in $u$ is below $10^{-33}$ before
truncation. At scale $10^{25}$ the error in the $j$th power is at most
$3j\,10^{-25}$ by induction, including each product rounding. Since
$|a_j|/j\le2$ and $J<10^6$, the total including integer division is at
most $10^{-25}\sum_{j\le J}(6j+1)<3.1\cdot10^{-13}$.
Here $Q\le1\,821\,582\,400$, $J\le213\,405$ and $1-u>2.8\cdot10^{-5}$,
so the derivative of the tail bound in $u$ is below $8\cdot10^{10}$.
The extra $10^{-10}$ per sum covers both errors and rounding of the tail.
For an approximation $s_1$ to $A(1)$ with error bound $e_1$, we check
$s_1>e_1$ and use $2(s_1-e_1)$ in denominators before taking square roots.
Among the 363 comparisons for B and D--F the smallest lower endpoint
rounds to $0.157738454$ ($P_{31}$, $m_0=13$).

For all eight references in A and eighteen in C, point counting and an
independent integer calculation each prove the stated lower bounds on
$P_0$. With $\eta$ now denoting Dedekind's function, the latter uses $\eta(2\tau)^2\eta(10\tau)^2$
\cite[(6)]{OS} and $\eta(\tau)\eta(2\tau)\eta(7\tau)\eta(14\tau)$
\cite[p.~46]{Re}, twists by the field character and tests the sign at
$v=1/2,2$. The coefficient twists here have the full factors. At each
shared ramified prime the twist is additive, and for $7\mid m_0$ the
character is unramified at 7. The point-count lower bounds on $P_0$
must exceed the goals by $10^{-12}$. Since $m_0\le1974$ and the
reference coefficients are nonzero integers, $L_{E,0}(1)>0.02$.

Counting reduced positive binary forms of fundamental discriminant $D$
gives $L(1,\chi)=2\pi h(D)/(w\sqrt d)$, where $w$ counts roots of unity
in the field. In \eqref{eq:bound} there are fewer than $10^4$ prime
powers, $\log n<10$, and the denominator of $B$ exceeds $0.4$. At
36 digits the two half-log weights have absolute errors below $10^{-29}$.
Their combined error is at most $10^4(200+1)10^{-29}$ since
$|A_{p,k}|\le200$. Even $10^5$ additions at magnitude $10^8$ with
relative error $10^{-35}$ cost at most $10^{-22}$. We add $10^{-15}$
to the bound for $\tfrac12\log R$, including rounding of the conductor
terms (\code{prime.upper}). After summing within each class we add
$10^{-12}$ to the maximum before comparing with the printed ceiling.

For Table~\ref{tab:lo} we checked $1\,158$ local classes. The nonzero
cusp components required 322 comparisons. The largest reference index
$t^2m_0$ was $164\,250$ (row 3375).

\subsection{Representation tests}
For $P=[a,b,c,d',e,f]$ complete the square to obtain
\[
 4aP=(2ax+fy+ez)^2+H(y,z),\qquad
 H=4a(by^2+d'yz+cz^2)-(fy+ez)^2 .
\]
Writing $H=By^2+D'yz+Cz^2$, minimise in each variable to bound
the search for $H\le4aT$ by
\[
 (4BC-D'^2)y^2\le 4C(4aT),\qquad (4BC-D'^2)z^2\le 4B(4aT).
\]
Put $s(w)=\min_{k\in\Z}|w-2ak|$. For each pair in the ellipse put
$s'=s(fy+ez)$. In array $s'$ mark the bit $(H+s'^2)/(4a)$ if at most
$T$. It suffices to take $y\ge0$, since negating both coordinates
preserves $H$ and reverses the residue. For each integer
$0\le w\le\sqrt{4aT}$ shift array $s(w)$ upwards by
$\Delta(w)=(w^2-s(w)^2)/(4a)$ and take the union through $T$.
Equal folded residues mean $w\equiv\pm(fy+ez)\bmod 2a$, so a choice
of sign gives integral $x$. Conversely every representation occurs
with $w=|2ax+fy+ez|$. Where $2ak$ is nearest to $w$,
$\Delta(w)=kw-ak^2$. These pieces agree at their endpoints and are
nondecreasing for $w\ge0$. Thus for each word we can stop when the
source index becomes negative or all required bits are present.

The fourteen tests found no exception among $1\,114\,791\,503$ eligible
positive inputs, counting each form separately. For $K_1,K_2$ we omitted
multiples of 49 by descent and the obstructed residues $21,35,42\bmod49$.
For A we tested every eligible positive input, for D every positive odd
integer and for F every positive integer prime to 5 within the limits.
For E we tested $N=24n+35$ with $n\ge0$ and report exceptions as $n$.
Every form represents zero.
\begin{center}\small
\begin{tabular}{@{}lrr@{}}
\toprule
Test & Inclusive limit & Exceptions\\
\midrule
Ramanujan &30\,000\,000&18\\
Fourteen forms &Table~\ref{tab:lo}&0\\
$K_1$, $K_2$ (eligible, $49\nmid m$) &200\,000\,000&53, 5\\
$P_{19}$, $P_{31}$ &630\,654, 420\,000&0, 0\\
Six-cores ($N=24n+35$)&21\,992\,387&4\\
$Q_{5b}$&50\,752\,966&0\\
\bottomrule
\end{tabular}
\end{center}
For each form we also enumerated triples directly and compared every
bit for $0\le N\le\min(T,100\,000)$. For Ramanujan's form a second
test agreed throughout the full range. It accepts $N$ exactly when
some $N-10z^2$ is zero or positive with even valuation at every prime
$3\bmod4$. The representation tests took 38 CPU seconds in the reference
run on x86-64 Linux with GCC 16.2.1 (\code{-O3}). Version 1.0.0 of
the supplement contains the source and reproduction instructions.\par\noindent
{\small\leanrepo.}

Rouse's 451-theorem \cite[Thm.~2]{Ro} still depends on the third
form in \S7 representing every positive odd integer.

\end{document}